\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Ian D'Ambrosio},pdftitle={Counting syzygies with a lightest body in the middle in the Newtonian three-body problem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\sect}[1]{\section{#1}}
\newcommand{\subsect}[1]{\subsection{#1}}
\allowdisplaybreaks[1]
\begin{document}
\title[Counting syzygies]{Counting syzygies with a lightest body in the middle in the Newtonian three-body problem}
\DeclareRobustCommand{\contactline}{\normalfont\small Nth Research Collective}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt]\contactline}
\date{December 27, 2026}
\begin{abstract}
For any three positive Newtonian masses, choose a body of minimum mass.
At zero angular momentum and any fixed negative energy, every finite
number of alignments occurs between equilateral triple collisions, with
that body in the middle every time. This answers Montgomery's 2007 counting
question. On complete collision-free orbits every finite run of the
chosen letter occurs, but an infinite run is impossible even in one
direction. The set of itineraries is nonclosed for every mass
triple. A run lasts a bounded physical time and its length forces
exponentially small size at one end. We determine the sharp exponent and the limiting ratios of successive sizes and time intervals. For release from rest we
compute the exponential decay rate of the area of initial shapes
giving at least $n$ such letters first. The proofs use a concave function
of size and shape and continuation of a nonzero shooting degree. We also show that the equilateral motion has the uniquely
shortest lifetime, separated by a positive gap from all others.
\end{abstract}
\maketitle

\sect{Two questions about alignments}

Put $G=1$, remove translations and work in the center-of-mass frame. The
equations and the energy are
\[
 \ddot q_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{|q_j-q_i|^3},
 \qquad H=\frac12\sum_i m_i|\dot q_i|^2-U,\qquad
 U=\sum_{i<j}\frac{m_im_j}{|q_i-q_j|}.
\]
All masses are positive. We impose $J=\sum m_i q_i\times\dot q_i=0$.
A noncollinear configuration with $J=0$ moves in a fixed plane. Indeed the normal
velocity components are annihilated by the three independent rows consisting
of the masses and the two mass-weighted in-plane coordinates. We use an
oriented plane and write $\times$ for the scalar cross product.

A \emph{syzygy} is a collinear instant. Its letter is the label of the middle
body. We exclude identically collinear solutions. At a collision-free syzygy
the crossing is transverse. In coordinates along the line let $v_i$ be the
normal velocities. Tangency to collinearity means $v_i=c+d q_i^{\parallel}$.
Linear and angular momentum force $c=d=0$, giving an identically collinear
solution by uniqueness.

The itinerary lists every letter in order, including repetitions. A block
is consecutive. We use classical trajectories with distinct positions in
the interior. A binary collision, if counted separately in a regularized
itinerary, interrupts a block of ordinary syzygies. Throughout, a prescribed
word has no unrecorded collisions between its letters.

Montgomery \cite[Discussion. Open questions]{M07} asks which numbers of syzygies occur
between triple collisions and whether every finite number occurs.
Problem 4 in \cite{ACS} asks about all bi-infinite words, all periodic
words and all finite words between equilateral triple collisions. We
distinguish the number of letters from their order. In particular,
adjacent equal letters are never cancelled. Theorem \ref{th:life}
answers a further question on the same page of \cite{M07} concerning
the minimum lifetime, with binaries regularized.

\begin{theorem}[The counting question]\label{th:count}
Fix any positive masses, $H<0$, $J=0$, and choose any index $i$ with
$m_i=\min_j m_j$. For each integer $n\ge0$ there is a solution from
equilateral triple ejection to equilateral triple collision, collision-free
in between, whose entire word is $i^n$. For positive even $n$ it can
start its second half from rest. For odd $n$ it can have time reversal
symmetry combined with reflection across the line at its central syzygy.
\end{theorem}

Here equilateral refers to the limiting shape after division by
$\rho=\sqrt{I}$, where $I=\sum m_j|q_j|^2$. The two ends can have
opposite orientations. The case $n=0$ is the equilateral homothetic solution.

\begin{theorem}[Finite and infinite runs]\label{th:main}
Keep the hypotheses on masses, energy, momentum and letter.
For each $n\ge1$ some complete collision-free solution has a block $i^n$.
There are positive constants $C,c$ depending only on the masses such
that on any regular segment with a block of $n\ge3$ such letters at
$t_1<\cdots<t_n$,
\[
 t_n-t_1\le C |H|^{-3/2},\qquad
 \min\{\rho(t_1),\rho(t_n)\}\le C |H|^{-1}\exp(-cn).
\]
In particular an infinite constant tail of that letter is impossible.
The optimal $c$ is $\gamma$ in \eqref{eq:rate}, with matching upper
and lower bounds up to constant factors in Theorem \ref{th:rate}.
\end{theorem}

Corollary \ref{cor:pattern} gives the corresponding local law. Deep
in either monotone branch of a run, in the direction of decreasing
$W$ defined in \eqref{eq:con}, successive sizes have limiting ratio
$e^{-2\gamma}$ and successive time intervals have ratio $e^{-3\gamma}$.

Here completeness means existence for all real times. It follows that for \emph{each fixed mass triple} the first two questions
in Problem 4 have negative answers. Even the constant periodic sequence
of a lightest body has no complete realization. Moreover the set of
complete itineraries, indexed by $\mathbb Z$ with any choice of origin,
is not closed in the product topology. Center longer and longer blocks
at zero to obtain a missing limit. Thus no list of forbidden finite
blocks, of any cardinality, can characterize this set. Theorem
\ref{th:count} resolves the count question in full. It gives prescribed
constant words for a lightest body, leaving the general finite-word
classification open.

\paragraph{Earlier results.}
Montgomery \cite{M02,M07} proved occurrence theorems for syzygies.
For equal masses, the even counts on the isosceles brake line go
back to Sim\'o \cite{Simo}, as described in \cite[Section 9]{HHMT}. Kaplan, Levi and Montgomery \cite{KLM} describe repeated letters and
oscillations near isosceles collapse. For the isosceles spiral rate,
see the account of Devaney's calculation \cite{Dev} in \cite[Section 9]{HHMT}.
For both historical attributions we consulted the survey, not the originals.

Moeckel \cite[p.~239]{M83} reports infinitely many equilateral
ejection--collision orbits for certain isosceles mass triples.
Infinitely many orbits need not give every crossing count.
For the earlier work on heteroclinic orbits and dynamics near triple
collision see also \cite{M84,M89}. We could not check those two
originals and make no priority claim relative to them.
Moeckel and Montgomery \cite[Section 2.1]{MM} already give every
sufficiently large count at zero angular momentum between equilateral
triple collisions. They take two equal base masses and assume nonreal
eigenvalues at the corresponding Euler point. This includes equal masses.
The apex is in the middle each time. Our counting theorem removes the
lower threshold and allows arbitrary positive masses with the chosen
lightest body in the middle. Separately, they realize reduced classes at small nonzero angular
momentum for near-equal masses. The reduced question at zero angular
momentum is separate. Wu \cite{Wu} has already claimed counterexamples
to all three unrestricted assertions of Problem 4 by forbidding three
consecutive occurrences of a \emph{heavy} body in a dominant-mass regime.
No result of that preprint is used here.

Dubiel \cite{Dub} states a result that implies negative answers to the
first two questions for each mass triple. We use only the statement
for comparison, not the proof. His result concerns collision-free
motions on a forward half-line in the center-of-mass frame at negative
energy and zero angular momentum.
If $\min(m_1,m_2)\le m_3$, body 1 or 2 lies in the middle at arbitrarily
late times. Thus the obstruction to a constant tail of 3 already covers
a tied minimum. It does not cover a strict minimum, for example
$(m_1,m_2,m_3)=(2,3,1)$.

\paragraph{Idea of the proof.}
Two Jacobi angles confine an entire run to a sector. There a fourth
root of a shape coordinate, multiplied by size, is strictly concave.
This controls both long flights and the singular ends of a shooting
problem. We compute its degree at equal masses using a scalar oscillator
and an independent transverse comparison. Compactness transports the
degree to arbitrary masses. Section \ref{sec:brake} uses the
expansion rates in two distinct directions near Euler collapse to
measure the set of triangles that begin a long run when released from rest.

\sect{A sector for a lightest body}\label{sec:sector}

Relabel so that $i=1$. Unless specified otherwise all estimates here and
below can be made uniform on compact families of positive masses with
$m_1\le m_2,m_3$. Put $\mu_{ij}=m_i m_j/(m_i+m_j)$ and $M=\sum m_i$. Use mass Jacobi vectors
\[
 X=\sqrt{\mu_{23}}(q_3-q_2),\qquad
 Y=\sqrt{\frac{m_1(m_2+m_3)}{M}}
 \left(q_1-\frac{m_2q_2+m_3q_3}{m_2+m_3}\right).
\]
Then $\rho^2=|X|^2+|Y|^2$. The shape sphere has coordinates
\[
 S=(u,v,z)=\rho^{-2}(|X|^2-|Y|^2,\,2X\cdot Y,\,2X\times Y),\qquad |S|=1 .
\]
Use $e=(1,0,0)$. For a pair $p=ij$ write $d_p=|q_i-q_j|$.
There is an equatorial unit vector $b_p$ for its binary collision such that
\begin{equation}\label{eq:aff}
 \begin{gathered}
 d_p^2=\frac{\rho^2}{2\mu_p}(1-b_p\cdot S),\qquad C_p=m_i m_j\sqrt{2\mu_p},\\
 U=\rho^{-1}V(S),\qquad V(S)=\sum_p C_p(1-b_p\cdot S)^{-1/2}.
 \end{gathered}
\end{equation}
Indeed the change of mass Jacobi coordinates acts orthogonally on the
two columns. The squared length of its first vector, divided by
$\rho^2$, is affine in $(u,v)$ with constant $1/2$ and linear part
of norm $1/2$. We have $b_{23}=-e$. For $p=1j$ with remaining index $k$,
\[
 c_p=e\cdot b_p=\frac{m_j M-m_1m_k}{m_j M+m_1m_k}>0
\]
by evaluating $u$ at $q_1=q_j$. The two such vectors lie on opposite
sides of $e$. The relations below follow from
$M I=\sum_p m_i m_j d_p^2$ and $\mu_{23}\ge \mu_{12},\mu_{13}$.
\begin{equation}\label{eq:balance}
 \sum_p (m_i+m_j)b_p=0,\qquad
 C_{23}\ge\sum_{p=12,13} c_p C_p .
\end{equation}
For the inequality take the $e$ component, using
$C_p=\sqrt2(m_i+m_j)\mu_p^{3/2}$.

With $T$ denoting kinetic energy, the equations at $J=0$ are
\begin{equation}\label{eq:shape}
 \ddot\rho=\rho|\dot S|^2/4-V/\rho^2,\qquad
 (\rho^2\dot S)'=\frac4\rho\nabla V-\Lambda S,\qquad
 \Lambda=\frac4\rho S\cdot\nabla V+\rho^2|\dot S|^2.
\end{equation}
Here gradients are ambient using \eqref{eq:aff}. Direct differentiation gives
\[
 2T=|\dot X|^2+|\dot Y|^2=\dot\rho^2+\rho^2|\dot S|^2/4+J^2/\rho^2.
\]
Local variations of size and shape lift to variations of $X,Y$ by
fixing the direction of a nonzero Jacobi vector in a local chart and
retaining the reference rotation. The last term has zero first variation
along $J=0$. Varying $T+V/\rho$ gives \eqref{eq:shape}.
Conversely the missing rotation is recovered by integrating its velocity
from $J=0$, since its coefficient is $\rho^2$. The angular Euler--Lagrange
equation is conservation of $J$, so this lift solves Newton's equations.

\subsect{Confinement between crossings}

Write $P_p=b_p\cdot S$ and put
\[
 \mathcal C=\{S\in\mathbb S^2:\ u-c_pP_p>0\quad(p=12,13)\}.
\]
On the equatorial plane the two inequalities cut out the open wedge
between the rays $b_{12},b_{13}$ containing $e$. In particular $u>0$
throughout $\mathcal C$, and $u\ge\min(c_{12},c_{13})$ on its equator.
The equatorial arc is exactly letter 1, as is seen by moving body 1
along the segment from 2 to 3.

\begin{lemma}[Sector]\label{lem:sector}
From the first to the last crossing of a run of 1's the shape is in
$\mathcal C$. This holds also on the open intervals from an equilateral
ejection to a first 1 and from a last 1 to an equilateral collision.
\end{lemma}
\begin{proof}
For $p=1j$ write $x=q_j-q_1$, $y=q_k-q_1$,
$\alpha=m_j/(m_1+m_j)\ge1/2$, and $Y_*=y-\alpha x$.
The inequality $u-c_pP_p>0$ is $x\cdot Y_*<0$. Indeed the latter
dot product divided by $\rho^2$ is linear in $(u,v)$ by the orthogonal
Jacobi change and vanishes on the ray $b_p$. Its sign at $e$ fixes
the choice of half-plane.

On a noncollinear interval choose the orientation so the angle $\phi$
from $x$ to $Y_*$ lies in $(0,\pi)$. Its limiting values are $\pi$ at
a letter 1 and at least $\pi/2$ at an equilateral end. For
$\mu=\mu_{1j}$, $\nu=m_k(m_1+m_j)/M$,
\[
 P=\left((\mu |x|^2)^{-1}+(\nu|Y_*|^2)^{-1}\right)^{-1},
 \qquad P\dot\phi=-\mu x\times\dot x
\]
by $J=0$. Newton's equations give
\begin{equation}\label{eq:torque}
 (P\dot\phi)'=-\mu m_k (x\times y)
                 (|y-x|^{-3}-|y|^{-3}).
\end{equation}
At a minimum below $\pi/2$ this is negative, since
\[
 |y-x|^2-|y|^2=(1-2\alpha)|x|^2-2|x||Y_*|\cos\phi<0 .
\]
At an interior minimum of $\pi/2$ the same contradiction holds unless
$\alpha=1/2$. In this case $\phi=\pi/2,\dot\phi=0$ gives the constant
angle solution of \eqref{eq:torque} for the given length functions.
Uniqueness contradicts the adjacent letter 1.
\end{proof}

\subsect{The concave function}

\begin{lemma}\label{lem:con}
In $\mathcal C$, for some $\kappa>0$ depending only on the masses,
\begin{equation}\label{eq:con}
 W=\rho u^{1/4},\qquad \ddot W\le -\kappa W/\rho^3 .
\end{equation}
This estimate holds at all energies.
\end{lemma}
\begin{proof}
For a function $g$ of $u$, substitution of \eqref{eq:shape} gives
\[
 (\rho g)''=\rho\left[(g/4-ug')|\dot S|^2+g''\dot u^2\right]
  +\rho^{-2}\left[4g'(V_u-uS\cdot\nabla V)-gV\right].
\]
For $g=u^{1/4}$ the first bracket is nonpositive. We need a lower
bound for
\[
 uV-(V_u-uS\cdot\nabla V)
 =\frac12\sum_p C_p
       \frac{u(2-P_p)-e\cdot b_p}{(1-P_p)^{3/2}} .
\]
The fraction for $23$ equals $\sqrt{1+u}$. For either other pair it
is at least $-c_p$. This is immediate if $P_p\le0$. If $P_p>0$,
use $u\ge c_pP_p$ to bound the numerator below by $-c_p(1-P_p)^2$.
By \eqref{eq:balance} the entire expression is at least
$C_{23}(\sqrt{1+u}-1)/2\ge \kappa u$. This proves \eqref{eq:con}.
\end{proof}

\sect{Time and size of a run}\label{sec:duration}

Newtonian scaling $q(t)\mapsto\lambda q(t/\lambda^{3/2})$ divides
$H$ by $\lambda$ and preserves zero angular momentum. We begin at $H=-1$.

\begin{lemma}[Uniform time bound]\label{lem:time}
A regular interval in $\mathcal C$ has bounded length in physical time
at $H=-1$. Any interval without a syzygy also has bounded length.
\end{lemma}
\begin{proof}
Let $l$ be the shortest distance. By $U\ge1$, $l\le D$ for a constant
$D$. We recall the matrix comparison (cf.\ \cite{Tsy}).
Write $Z=[X\ Y]$ and $d_p=|Z a_p|$ with fixed vectors $a_p$.
Then $\ddot Z=-ZA$ with $A=\sum_{p=ij} m_i m_j d_p^{-3}a_p a_p^t$.
Between syzygies $B=Z^{-1}\dot Z$ is symmetric since
$\dot Z Z^t$ is symmetric by $J=0$. Thus $B'=-A-B^2$ and
$(\tr B)'\le-c_0-(\tr B)^2/2$, with $c_0>0$ by the bound on $l$.
Integration after taking an arctangent proves the second assertion.

We show that there exist $L,T_0$ such that any interval in the sector
with $\rho\ge L$ has length at most $T_0$. Otherwise take intervals
with both their lengths and the minimum size tending to infinity.
The short pair is fixed on each interval and contains 1, since $u>0$
forces $d_{23}$ comparable to $\rho$. Write $x$ for its separation vector
and $Y_*$ for the exterior Jacobi vector as in Lemma \ref{lem:sector}.
Then $x\cdot Y_*<0$, and, with $A_*=m_1+m_j$,
\[
 \ddot x=-A_* x/l^3+O(l/\rho^3),\qquad
 |\ddot Y_*|=O(\rho^{-2}).
\]
The first error is a difference of exterior forces, estimated by the
mean value theorem. In the middle half of each interval choose a point
with $\ddot l>-A_*/(2l^2)$. Otherwise $0<l\le D$ would have its second
derivative bounded above by a negative constant for arbitrarily long
times, contradicting the midpoint concavity estimate.

Use the chosen length $l$ and its $3/2$ power as units. Scaled velocities
are bounded by energy. The radial acceleration formula gives squared
scaled tangential speed at least $A_*/2-o(1)$. Pass to limiting masses,
initial inner data and exterior direction along a subsequence. The inner
limit is a nonradial Kepler motion with nonpositive energy, since in
original units
\[
 \mu_{1j}|\dot x|^2/2-m_1m_j/l\le H+O(1/\rho).
\]
On every compact scaled interval the limiting motion avoids collision
and ordinary continuous dependence applies. Indeed the exterior
distance in scaled units tends to infinity, its initial speed is bounded,
and its acceleration tends uniformly to zero, so its direction freezes.
The intervals exhaust the line since $l\le D$. The entire Kepler motion
would thus lie in a closed half-plane through its focus. This is impossible
for an ellipse or a nonradial parabola, the latter sweeping angle $2\pi$
over the whole line.

Fix such a large $L$. On a component of $\rho>L$ with both endpoints
at $L$, $|Y_*|$ is bounded by its endpoint maximum plus $C T_0^2/L^2$
by subtracting the chord. This bounds $\rho$ there. Discarding at most
$T_0$ at each end of the original interval therefore leaves $\rho\le L'$
for a fixed $L'$. Now $W>0$ and $\ddot W\le-\kappa W/(L')^3$ bound
the remaining length by Sturm comparison. All arguments allow varying
masses in the compact family specified above.
\end{proof}

\subsect{What a near binary can do}

In the notation of Lemma \ref{lem:sector}, put $l=|x|$ and
$A_*=m_1+m_j$. Assume $H\le0$ on a sector arc with each end either
a letter 1 or an equilateral triple collision.

\begin{lemma}\label{lem:peri}
Uniformly on each compact family of positive masses with $m_1$ minimal,
there are constants $\eta,\delta,c_0>0$ such that at every interior
time with $l/\rho<\eta$,
\begin{equation}\label{eq:slow}
 |\dot l|\sqrt l\le\delta\quad\Longrightarrow\quad
 l^2\ddot l\le-c_0 .
\end{equation}
The ratio $l/\rho$ has no interior local minimum below $\eta$.
Moreover $l/\rho$ is uniformly bounded below at all \emph{interior}
syzygies of the arc.
\end{lemma}
\begin{proof}
Allow the masses to vary in that family. In each contradiction sequence
pass to a subsequence with fixed pair and convergent masses. The limiting
masses are positive and still satisfy the weak ordering. Reduced masses
and their reciprocals stay bounded. Thus the kinetic energy controls
both relative velocities with a common constant. The distant body's
force and its first spatial derivative at distance $R$ are bounded by
$C/R^2$ and $C/R^3$, respectively, with a common $C$.

Take a sequence of interior points with $l/\rho\to0$ and use length
and time units $l,l^{3/2}$ evaluated at the points. Thus $l=1$ there,
$\rho\to\infty$ and scaled velocities are bounded by energy.
If $\dot l\to0$ in these units, we claim that the scaled inner angular
momentum tends to zero. Otherwise a subsequence has a nonradial
Kepler limit of nonpositive energy relative to a fixed outer direction,
just as in Lemma \ref{lem:time}.

This limit starts with zero radial speed. Choose orientation and
time direction so the lift of the angle from $x$ to $Y_*$ starts in
$[\pi/2,\pi]$ and decreases. The comparison angle reaches $\pi/4$ in
finite scaled time, since an ellipse winds and a parabola starting
at periapsis sweeps $\pi$ in either time direction in the limit.
Its angular derivative is strictly negative up to that time. By
continuous dependence the same strict decrease holds for sufficiently
late members of the sequence up to the earlier of the comparison
time and the end of the arc. A regular end would require return to
$\pi$. A triple end is impossible by separation on the compact
comparison arc. Reaching the comparison time violates $x\cdot Y_*<0$.
This proves the claim. The radial acceleration therefore equals
$-A_*+o(1)$ in scaled units, giving \eqref{eq:slow} by contradiction.
At a minimum of $l/\rho$ we would have $\dot l=l\dot\rho/\rho=o(1)$
and $\ddot l\ge l\ddot\rho/\rho\ge-o(1)$ by \eqref{eq:shape}, since
$U$ is bounded in these units. Shrinking $\eta$ proves the second assertion.

Finally suppose such a sequence occurs at interior letters 1. In
the same scaled units choose the time direction with $\dot l\le0$
and follow the solution toward the next letter 1 or arc endpoint.
Initially $|Y_*|=N\to\infty$. While $|Y_*|\ge N/2$ and $l\le1$,
the length $l$ strictly decreases after the start by \eqref{eq:slow}.
Moreover
\[
 |\dot l|^2\ge c_1(1/l-1),\qquad c_1=\min(\delta^2,2c_0).
\]
Indeed, as a function of $l$, $b=|\dot l|^2$ has derivative
$2\ddot l\le-2c_0/l^2$ while $b\le\delta^2/l$. Starting below this
threshold, integrate toward larger lengths up to the first equality
or up to length 1. Either case gives the bound, which is immediate
above the threshold. Thus elapsed time is at most
$\int_0^1[c_1(1/l-1)]^{-1/2}\dd l$, a fixed constant. Bounded initial
exterior speed and $|\ddot Y_*|\le C/N^2$ preclude reaching $N/2$
in this time. Since the arc is regular in the interior, the next
event must therefore be another letter 1, with $l$ decreasing over
the gap. An equilateral end is impossible under these bounds.

On this gap $P$ in \eqref{eq:torque} is comparable to $l^2$.
With $\psi=\pi-\phi$, the exterior inverse cubes differ by at most
$Cl/N^4$, so
\[
 |(P\dot\psi)'|\le C N^{-3}l^2|\psi| .
\]
Integration against $\psi$, which vanishes at both ends, yields
$\int l^2\dot\psi^2\dd t\le C N^{-3}\int l^2\psi^2\dd t$.
Integrating $\dot\psi$ from the start and using monotonicity of $l$
and Cauchy--Schwarz gives
$\int l^2\psi^2\dd t\le(\Delta t)^2\int l^2\dot\psi^2\dd t$.
This is impossible for large $N$, proving the lemma.
\end{proof}

It follows that on the portion from the second to the penultimate
letter of any run, all $d_p/\rho$ are uniformly bounded below. Indeed
apply the minimum assertion between these letters, using
$d_{23}/\rho\ge1/\sqrt{2\mu_{23}}$. The same uniform separation
holds on the entire open arc for a nonempty constant word between
equilateral triple collisions.

\sect{Shooting to a triple collision}\label{sec:compact}

To prove Theorem \ref{th:count} use $m_1=1$, $m_2,m_3\ge1$, since
a common mass factor is absorbed by a time change. Vary $(m_2,m_3)$
along the straight segment from $(1,1)$ to the prescribed pair.
A main issue is that a crossing could disappear at a collision as the
masses vary. We prove compactness with the number of crossings fixed.

\subsect{Equations at size zero}

Set $\dd t=\rho^{3/2}\dd s$, $a=\sqrt\rho\,\dot\rho$, $w=S'$,
where primes now denote $\mathrm d/\mathrm ds$. Write $D_s$ for
covariant differentiation on the unit sphere. Equations \eqref{eq:shape}
give
\begin{equation}\label{eq:mcg}
 \begin{split}
 \rho'&=a\rho,\qquad S'=w,\qquad D_s w=4\nabla_{\mathbb S^2}V-aw/2,\\
 a'&=|w|^2/8+H\rho,\qquad
 a^2/2+|w|^2/8=V+H\rho .
 \end{split}
\end{equation}
This is the McGehee time change. The equations are regular at $\rho=0$
away from binary shapes. We record two facts about rest points.

First, the two equilateral shapes $L^\pm$ are the only absolute minima
of $V$, with common value $V_L$. Indeed, $V$ as a function of $(u,v)$
is strictly convex with positive definite Hessian by \eqref{eq:aff},
since the $b_p$ span the equatorial plane. Its gradient vanishes at
equal distances by \eqref{eq:balance}. Thus these are the only critical
shapes off the equator. They have positive definite spherical Hessian.
At either point with $a_L=-\sqrt{2V_L}$ and $\rho=0,w=0$, eliminate
$a$ by the negative square root in \eqref{eq:mcg}. The radial eigenvalue
is $a_L$ and the two shape pairs solve
$\lambda^2+a_L\lambda/2-4d=0$ for Hessian eigenvalues $d>0$. Each pair
has one negative root and one positive root. The stable eigenspace
projects isomorphically onto $(\rho,S)$. Consequently the local stable
manifold is a smooth graph
\begin{equation}\label{eq:graph}
 w=\mathcal G(\rho,S;H,m)
\end{equation}
in local coordinates. We give the parameter argument below.
Here $m$ denotes the masses. The equations extend to small negative
$\rho$ for this application. The graph includes every forward orbit
staying sufficiently near the rest point, and points on a sufficiently
small part of it stay close and converge. Charts and neighborhoods can
be taken uniformly over compact parameter sets.

To see this, translate each equilibrium to zero and freeze the linear
part $B$ at one reference parameter. For the stable and unstable
projections $P,Q$ the block equations above give
\[
 \|e^{Bt}P\|+\|e^{-Bt}Q\|\le M e^{-2\delta t}\quad(t\ge0)
\]
for some $M,\delta>0$. Write the field as $By+f(y)$, suppressing the
parameters. The remainder vanishes at zero. Its derivative is arbitrarily
small on a small ball for parameters near the reference value.
Cut it off smoothly outside that ball, leaving the half ball unchanged.
The cutoff derivative costs only a fixed factor since $|f(y)|\le
|y|\sup\|Df\|$. Denote the resulting Lipschitz bound by $\epsilon$.

Prescribe $Py(0)=h$. A bounded forward path must satisfy
\begin{align*}
 y(t)={}&e^{Bt}h+\int_0^t e^{B(t-r)}P f(y(r))\dd r\\
 &-\int_t^\infty e^{B(t-r)}Q f(y(r))\dd r .
\end{align*}
Here $t$ denotes rescaled time. Variation of constants gives the second
integral by sending the unstable terminal condition to infinity.
Conversely differentiation recovers the equation. In the uniform norm
and in $\sup_{t\ge0} e^{\delta t}|y(t)|$, the integral operator has
Lipschitz constant at most $2M\epsilon/\delta<1/2$ for small enough
$\epsilon$. Iteration from zero therefore converges in both norms to
the same unique path. Its weighted norm is at most $2M|h|$.
For small $h$ this path never reaches the cutoff.

Call the right side $T(y,p)$, with $p$ collecting $h$ and the parameters.
On bounded continuous paths with the uniform norm, uniform Taylor
estimates and the integrable kernels give smoothness of $T$.
Subtracting fixed point equations gives local Lipschitz dependence on
$p$, since the path term absorbs at most half the difference.
Taylor expansion now gives derivative $(I-D_yT)^{-1}D_pT$.
The geometric series gives the inverse, and induction gives smoothness.
At the reference equilibrium the variation in $h$ is $e^{Bt}\Delta h$.
Thus the inverse function theorem at time zero gives the asserted graph
over $(\rho,S)$. A finite cover gives uniform neighborhoods on compact
parameter sets. On overlaps the graphs agree after shrinking, since
each small path stays in both characterizing neighborhoods.

Second, at an equatorial critical shape in the sector, the linear
height equation oscillates near collapse. In the notation of
Lemma \ref{lem:time}, at such a shape with size one the occupied line
in the column index space is an eigenline of $A$ with eigenvalue $V$.
Indeed shape criticality gives criticality on the size sphere by composition.
Homogeneity then gives $\ddot Z=-VZ$. Write $\nu$ for the other eigenvalue.
From \eqref{eq:aff},
\[
 4 S\cdot\nabla V=\sum_{p=ij}(m_i+m_j)d_p^{-3}-2V=\nu-V .
\]
Rescale the outer separation to 1 and write $r=d_{12}$, $t=d_{13}$,
so $r+t=1$. Both eigenvalues scale by the same factor. Denote them
now by $\lambda,\nu_*$. Subtracting collinear accelerations gives
\begin{align*}
 \lambda&=m_2+m_3+r^{-2}+t^{-2}\\
 &= (1+m_2)/r^3-m_3(t^{-2}-1)/r
  = (1+m_3)/t^3-m_2(r^{-2}-1)/t .
\end{align*}
Subtract $\lambda$ from the trace to find
\[
 \frac{\nu_*}{\lambda}
 =\frac1\lambda\left(\frac{m_2+t}{r^3}+\frac{m_3+r}{t^3}\right)
 > \frac{m_2+t}{m_2+1}+\frac{m_3+r}{m_3+1}\ge\frac32 .
\]
The last inequality uses $m_2,m_3\ge1$. The exact height equation is
\begin{equation}\label{eq:height}
 z''+(a/2)z'+\big(|w|^2+4S\cdot\nabla V\big)z=0.
\end{equation}
Setting $\zeta=\rho^{1/4}z$ subtracts $a'/4+a^2/16$ from the last
coefficient and removes the first derivative. At an equatorial collapse
rest point the new coefficient is $\nu-V-V/8>0$.
There are only finitely many critical points on any compact equatorial
arc away from binaries, since the restriction is analytic and tends to
infinity at the binary endpoints of each component.

\subsect{Two shooting surfaces}

For even $n=2j>0$ or odd $n=2j+1$ use the following initial data at
$s=0$, always with $\rho=1$, $a=0$.
\[
 \begin{array}{c|c|c}
  & S & w\\ \hline
 \text{even} & z>0 & 0\\
 \text{odd} & \text{equator of letter 1} & (0,0,h),\ h>0
 \end{array}
\]
Restrict to $H<0$ as determined by \eqref{eq:mcg}. Both surfaces have
dimension two. Use $(u,v)$ for the even disk and equatorial angle and
$h$ for the odd surface. The angle lies in $(-\pi/2,\pi/2)$ since
$u>0$. Time reversal, combined in the odd case with $z\mapsto-z$,
extends the positive half to the negative half. In the odd case the
actual velocities at the initial instant are normal to the collinear
configuration. Size and equatorial shape derivatives vanish, hence the
two longitudinal Jacobi derivatives vanish. Thus the symmetry lifts to
physical reflection across that line.

Call an initial point a \emph{hit of count $j$} if the positive
half-orbit ends at an equilateral triple collision, has precisely $j$
crossings in $s>0$, all of letter 1, and no other collisions.
Its terminal sign is $(-1)^j$ with positive initial hemisphere. We
require convergence in \eqref{eq:mcg} to the corresponding rest point.
We will produce such hits. Their reflected full orbits have the desired
word. In what follows fix one parity and admissible $j$.

\begin{lemma}[Compactness of the shots]\label{lem:compact}
The set of hits, including the mass parameter along the segment,
is compact. Convergence to the prescribed rest point is uniform on
this set in the sense that for each neighborhood all these forward
orbits stay in it after a common finite $s$.
\end{lemma}

\begin{proof}
By reflection and Lemma \ref{lem:sector} each entire open orbit lies
in the sector. By Lemma \ref{lem:peri} and the equilateral endpoint
values of $d_p/\rho$, all normalized distances have a uniform positive
lower bound. Indeed a small global minimum for either $1j$ is impossible,
and $d_{23}/\rho$ is bounded below by $u>0$ and \eqref{eq:aff}.
In particular $V$, its derivatives on these shapes, $|H|$, $|a|$ and
$|w|$ are bounded. The bound on $H$ uses the initial size one.

In fact $H$ stays away from zero. If a sequence had $H\to0$, use the
physical time identity
\begin{equation}\label{eq:lj}
 \ddot I=4H+2U .
\end{equation}
On any fixed time interval before collision, $\rho^{3/2}\le1+Ct$
by the bound on $a$. Hence $\ddot I>0$ there for all sufficiently late
members of the sequence. Since $I(0)=1$, $\dot I(0)=0$, the collision
times would tend to infinity. But $\dot W(0)=0$ for both shooting
surfaces, and $W$ is positive, decreasing and concave thereafter.
For any $t>0$ before collision, integrating \eqref{eq:con} and using
the tangent line yields, with $T$ the collision time,
\begin{equation}\label{eq:remain}
 T-t\le \frac{W(t)}{-\dot W(t)}
       \le\left(\kappa\int_0^t\rho(\xi)^{-3}\dd\xi\right)^{-1}.
\end{equation}
Taking $t=1$ contradicts divergence of $T$.

Lemma \ref{lem:time} and scaling now bound $T$ uniformly, hence also
$\rho$. By \eqref{eq:lj} and $\dot I=2\sqrt\rho\,a$ vanishing at both
ends of the half-orbit,
\[
 \int_0^T\frac{\dd t}{\rho}\le C,\qquad
 \int_0^\infty \rho\dd s=\int_0^T\frac{\dd t}{\sqrt\rho}\le C,\qquad
 \int_0^\infty |w|^2\dd s\le C .
\]
The last bound follows by integrating the $a$ equation.

Take a convergent subsequence of mass parameters and initial data in
the closures of the shooting surfaces. On each bounded $s$ interval
the orbits converge by regularity of \eqref{eq:mcg} and the uniform
bounds, with $\rho$ positive there. All three integral bounds pass
to the limit (for the first use $\dd t/\rho=\sqrt\rho\,\dd s$).
It follows that $\rho,w\to0$ by uniform continuity and $a$ has a
limit by its equation. The limiting forward orbit tends to a rest
point. Indeed each accumulation point belongs to an invariant limit
set with $\rho=w=0$, so is critical by \eqref{eq:mcg}. These points
are finite in number by the critical shape description above and
the limit set is connected. The limiting $a$ is negative by the
energy equation and $\rho\to0$.

It cannot be an equatorial rest point. Such a point in the closed
sector away from binaries has letter 1. By \eqref{eq:height} the
transformed coefficient would be bounded below by a positive constant
on the limit orbit for all large $s$. On a sufficiently long fixed
interval, the same bound with a factor $1/2$ would hold for the
approximating orbits, forcing more than $j$ zeros by Sturm comparison.
This argument works even if the limit is identically collinear.
Thus the limit approaches an equilateral rest point. In particular
the central shapes in the even case cannot tend to the equator and
the initial speed in the odd case cannot tend to zero, since either
would give an identically collinear limit.

It remains to exclude late crossings lost in this convergence.
Fix a large $s_0$ and let $t_0$ be the corresponding physical time
on each orbit. The denominator integral in \eqref{eq:remain} equals
$\int_0^{s_0}\rho^{-3/2}\dd s$. It converges for fixed $s_0$ to the
corresponding integral on the limit orbit, and the latter tends to
infinity as $s_0\to\infty$. Thus $T-t_0$ is arbitrarily small for
large $s_0$ and all sufficiently late members. On those tails
\[
 \int_{s_0}^\infty \rho\dd s\le C\sqrt{T-t_0},\qquad
 \int_{s_0}^\infty |w|^2\dd s
 =8\left(a_L-a(s_0)-H\int_{s_0}^\infty\rho\dd s\right).
\]
Both integrals are small since $a(s_0)$ on the limit orbit tends to the same
limiting value of $a_L$ for either orientation. Bounded derivatives
give uniform smallness of $\rho,w$ there, and the equation for $a$
gives uniform closeness to $a_L$. Energy then confines $V$ near
its absolute minimum. By compactness this confines the shape to
disjoint small neighborhoods of the two equilateral shapes. Continuity
and the specified terminal sign select just one of these neighborhoods.

Hence all crossings occur on a common compact $s$ interval along
this subsequence. Transversality preserves the count, including the
simple initial zero in the odd case. The letters persist because
normalized binary collision has been excluded. This proves compactness
and, by the same subsequence argument, uniform entry and stay.
\end{proof}

\subsect{The degree to be computed}

Choose a common sufficiently late time $s_*$ by Lemma \ref{lem:compact}.
Near the compact set of hits define a map to $\R^2$ by following the
initial conditions to $s_*$ and taking
\begin{equation}\label{eq:residual}
 \mathcal F=w-\mathcal G(\rho,S;H,m)
\end{equation}
in coordinates $(u,v)$ on the terminal hemisphere, with the corresponding
velocity components. We use the branch $a<0$ here. Shrink the neighborhood so solutions
exist up to $s_*$ with exactly the specified crossings through that time.
This uses transversality and continuity on compact intervals. Make
the terminal neighborhood small enough that the stable graph converges
without further crossings. Thus the zeros in this neighborhood are
exactly the hits. Conversely all hits lie in the graph at $s_*$.

Take a relatively open bounded neighborhood of this compact zero set
in the parameter cylinder, with closure inside the domain just described.
We only need the parity of a planar winding number. In each slice
enclose all zeros in the interior of a finite union of closed grid
rectangles contained in the slice. A fine grid suffices by compactness.
Along the exposed edges, oriented with the interior on the left, sum
the changes of argument of $\mathcal F$. Divide by $2\pi$ and take
the parity. This is the mod-two degree used below.

Indeed, subdivide each edge until each image lies in an open half-plane
bounded by a line through zero. Local arguments give the same changes
under refinement since branches differ by constants. The oriented ends
balance at each vertex, so the sum is an integer multiple of $2\pi$.
It varies continuously under deformations avoiding boundary zeros,
since the same subdivisions work locally. A zero-free closed cell
contributes zero by contraction to a point. To compare two enclosures,
refine to a common grid. Each cell belonging to only one enclosure is
zero-free even on its boundary, since every zero is interior to both.
Summing the signed boundary changes of these cells cancels internal
edges and proves independence. In particular nonzero degree forces a zero.

The degree of each two-dimensional slice at zero is
constant along the parameter interval. To see this for varying slices,
at any parameter enclose its compact zero set in a smaller open set
with closure in that slice. Nearby slices contain this closure and
have no zeros outside the smaller set by compactness. Excision and
homotopy invariance on the fixed set apply, with degree zero for an
empty slice. It remains to compute the degree at equal masses.

\sect{Why the transverse direction contributes degree one}

At equal unit masses let $D_i=d_{jk}^2/\rho^2$ where
$\{i,j,k\}=\{1,2,3\}$. The $D_i$ have the form $1+e_i\cdot S$ with
$e_1=e$ and $e_2,e_3$ at angles $\pm2\pi/3$ to $e$.
Inside $\mathcal C$ we have
\[
 p=D_1-D_2>0,\quad q=D_1-D_3>0,\quad D=p+q=3u,\quad p-q=\pm\sqrt3 v .
\]
These inequalities follow directly from the wedge description.
Let $\mathcal L f=\frac{\mathrm d}{\mathrm dt}(\rho^2\dot f)+\Lambda f$.
Projection of \eqref{eq:shape} gives
\begin{equation}\label{eq:diff}
 \begin{gathered}
 \mathcal L(D_i-D_j)=\frac{\beta_{ij}}\rho(D_i-D_j),\\
 \beta_{ij}=3\frac{D_j^{-3/2}-D_i^{-3/2}}{D_i-D_j}
 =\frac92\int_0^1((1-t)D_i+t D_j)^{-5/2}\dd t .
 \end{gathered}
\end{equation}
Dots denote physical time derivatives and subscripts denote
differentiation in the new variable $\sigma$ defined by
\[
 k=\frac{p-q}{p+q},\qquad \frac{\dd\sigma}{\dd t}=\frac1{\rho^2D^2}.
\]
Cancellation of $\Lambda$ gives
\begin{equation}\label{eq:ratio}
 k_\sigma=2\rho^2(q\dot p-p\dot q),\qquad
 k_{\sigma\sigma}=2\rho D^2 p q(\beta_{12}-\beta_{13})=A k,\qquad A>0.
\end{equation}
Indeed the integral in \eqref{eq:diff} is strictly decreasing in $D_j$
with strictly negative derivative, so the difference is $D_3-D_2=Dk$
times a smooth positive factor, even at equality.

\begin{proposition}[Rigidity]\label{prop:rigid}
At equal masses every nonempty constant word between equilateral triple
collisions forces an isosceles solution with the prescribed middle body
as apex.
\end{proposition}
\begin{proof}
The sector contains the whole open arc by Lemma \ref{lem:sector}.
At either equilateral end $t_*$ we have $|\dot\rho|\le C/\sqrt\rho$
by energy. Thus $\rho\le C'|t-t_*|^{2/3}$ and $\sigma$ runs over the
entire line since $D$ is bounded above. By \eqref{eq:ratio},
$(k^2)_{\sigma\sigma}=2k_\sigma^2+2A k^2\ge0$. Since $|k|<1$, this
forces $k=0$. Then $v=0$, so $X\perp Y$. Their lines of motion are fixed, since writing $X=f e_*$, $Y=g\mathcal J e_*$
with $e_*$ unit, $f>0$ and $\mathcal J$ a quarter turn gives
$J=(f^2+g^2)e_*\times\dot e_*=0$.
\end{proof}

At the equal-mass endpoint of the homotopy, all hits are therefore
on the line $v(0)=0$ of their shooting surface. On either surface
we can use $v(0)$ as a transverse coordinate near this line.
The equations, the local graph and the two shooting surfaces respect
$v\mapsto-v$. Thus the second component $\mathcal F_v$ of
\eqref{eq:residual} vanishes identically on the line.

\begin{lemma}\label{lem:trans}
At each equal-mass hit, $\partial\mathcal F_v/\partial v(0)\ne0$.
\end{lemma}
\begin{proof}
Otherwise the transverse variation would be tangent at $s_*$ to the
local stable graph. Indeed the first component of the residual has
zero transverse derivative by reflection, and $H$ also has zero
transverse derivative. The varied shape and its $s$ derivative would
then remain bounded to $s=\infty$, by exponential contraction of
tangent vectors on the local stable manifold.

On the other hand, along this variation $\xi=\delta k$ satisfies
$\xi_{\sigma\sigma}=A\xi$ on the reference hit. Variations of the
time change contribute zero since the reference $k$ vanishes
identically. We have $\xi(0)\ne0$ and $\xi_\sigma(0)=0$, the latter
because the initial equatorial components have zero velocity on
both shooting surfaces. Changing the sign of the variation if necessary, $\xi_\sigma$ is positive
and strictly increasing at positive times. Yet the variation of the
first identity in \eqref{eq:ratio}, written as
\[
 k_\sigma=2\sqrt\rho\left(q\,\frac{\dd p}{\dd s}-p\,\frac{\dd q}{\dd s}\right),
\]
tends to zero, since the bracket vanishes on the reference orbit and
its variation is bounded. This contradiction proves the lemma.
\end{proof}

It follows that the mod-two degree is the one-dimensional degree of
$\mathcal F_u$ on the isosceles line. More explicitly, cover the compact
set of line hits by a finite union of disjoint open intervals with
endpoints off the set and closures in the domain of the residual.
Take thin rectangles on which $\mathcal F_v/v(0)$ extends continuously
with constant nonzero sign on each rectangle. Homotope this quotient
to its sign and then replace the first component by its restriction
to the line. The zeros throughout are exactly the line hits. The
degree on each rectangle now counts a sign change of the scalar
residual between the two endpoints. Indeed, interpolate the scalar
function linearly between its endpoint values by a straight-line
homotopy. No boundary zero occurs. Equal signs give winding zero,
and opposite signs give a rectangle winding once in one orientation
or the other. Summing modulo two proves the assertion.

\sect{The scalar degree and the counting theorem}\label{sec:shoot}

We use the reflection and crossing count of Moeckel and Montgomery
\cite[Section 2.1]{MM}. Here we need the parity of the shooting degree
for each count, including the smallest ones.

Use scalar coordinates in this section only. The base bodies are at
$(\pm X,y_b)$ and the apex at $(0,y_b+Y)$, with $y_b=-Y/3$,
$X>0$. Choose the order of the base so the sign of $Y$ is the sign
of the height $z$. Put $\chi=Y/X$. The sphere coordinate on the
meridian is $u=(3-\chi^2)/(3+\chi^2)$. In particular the open sector on this
meridian is $|\chi|<\sqrt3$. Its only crossings are of letter 1 at $\chi=0$.

On the even shooting line the data can be scaled to $X=1$ with
both physical velocities zero. On the odd line they scale to $X=1$,
$\dot X=0,\chi=0,\dot Y>0$. In that case the parameter $\dot Y$
after scaling is a fixed positive multiple of the former initial
height speed, since the initial shape is fixed. These are smooth
line coordinates in a neighborhood of every hit. Scaling leaves
the shape, its McGehee velocity and the time $s$ unchanged.

\subsect{An increasing energy for the shape variable}

Set $d_*=\sqrt3$, use $\mathrm dt=X^{3/2}\dd\tau$, and write $b=-\sqrt X\dot X$,
$p=\chi'$ with primes in this section denoting $\tau$ derivatives. Directly
from Newton's equations,
\[
 \ddot X=-\frac{1}{4X^2}-\frac{X}{(X^2+Y^2)^{3/2}},\qquad
 \ddot Y=-\frac{3Y}{(X^2+Y^2)^{3/2}}.
\]
In particular $\mathrm d(X^2\dot \chi)/\mathrm dt=X\ddot Y-Y\ddot X=-f(\chi)/X$ with the
function below. Changing time gives
\begin{equation}\label{eq:shoot}
 \begin{split}
 X'&=-b X,\qquad b'=A(\chi)-b^2/2,\qquad A(\chi)=1/4+(1+\chi^2)^{-3/2},\\
 \chi'&=p,\qquad p'=b p/2-f(\chi),\qquad
 f(\chi)=\chi\big(2(1+\chi^2)^{-3/2}-1/4\big).
 \end{split}
\end{equation}
Thus $f$ has the sign of $\chi$ on $0<|\chi|<d_*$. Put
\[
 F(\chi)=\left(2-\frac{2}{\sqrt{1+\chi^2}}-\frac{\chi^2}{8}\right),\qquad
 E=\frac12p^2+F(\chi),\qquad E'=b p^2/2.
\]
The barrier height at either end of $[-d_*,d_*]$ is $B=5/8$.

Start at $X=1,b=0$. Until the first exit from $|\chi|<d_*$, $b$ is
positive for $\tau>0$, bounded above by $\sqrt{2A(0)}$, and bounded
below away from zero after unit time by scalar comparison with
$b'=1/4-b^2/2$. An exit at finite time is transverse by uniqueness at
$(\pm d_*,0)$ in the $(\chi,p)$ variables. If there is no exit, the solution
exists for all positive $\tau$ (the last equation grows at most linearly
in $p$), and $E\le B$. Indeed, once $E>B$, $|p|$ stays bounded below
until exit.

For nonzero initial shape data with no exit, $\int_1^\infty p^2\dd\tau$
is finite. Since $p'$ is bounded, $p\to0$. Every limit point of
$(\chi,p,b)$ has $f(\chi)=0$. Indeed, translate time to a convergent sequence of states
and use continuous dependence for a fixed short interval, on which the
limit has $p$ identically zero. The possibility $\chi=0$ is excluded by
$E\ge E(0)>0$. Thus $\chi\to d_*$ or $\chi\to-d_*$, and there are only
finitely many zeros. Also $X\to0$ exponentially, so physical time
to the equilateral triple collision is finite. The sign of $\chi$ at that
end specifies the orientation.

On such a nonexit trajectory, $b\to\sqrt{2A(d_*)}$ by scalar comparison.
Since $\rho/X$ is a smooth positive function of $\chi$ near either end,
the time $s$ tends to infinity and the McGehee state converges to the
required collision rest point by the energy equation. Conversely every
line hit stays strictly inside this strip by the sector lemma. Thus,
for the prescribed count, nonexits are precisely the zeros in the
degree calculation.

\subsect{Shooting without skipping a count}

Consider two connected parameter intervals of initial data,
both with $X=1,b=0$.
\[
 \begin{array}{c|cc|c}
   & \chi(0)&p(0)&\text{range}\\ \hline
 \text{even}&h&0&0<h<d_*\\
 \text{odd}&0&h&0<h<h_*
 \end{array}
\]
Choose $5/4<h_*^2<15/2$.
All energies $H$ are negative. In the odd family at time zero the
physical kinetic and potential terms are $h^2/3$ and $5/2$.
Count zeros in \emph{positive} $\tau$ before exit or over the whole
positive half-orbit if there is no exit. Call this integer $N(h)$.

First, $N$ is unbounded near $h=0$ in both families. At $\chi=p=0$ one
has $b'=A(0)-b^2/2$ and $b\to\sqrt{2A(0)}$. The linear shape equation
$\chi''-b \chi'/2+f'(0)\chi=0$ becomes, on setting $\zeta=X^{1/4}\chi$,
\[
 \zeta''+\left(f'(0)+b'/4-b^2/16\right)\zeta=0.
\]
The coefficient tends to $7/4-A(0)/8>0$. Sturm comparison gives
infinitely many simple zeros of each nontrivial linearized solution.
Differentiating in $h$ on fixed compact time intervals gives arbitrarily
many before exit for small $h>0$.

Second, the odd family has an open interval with $N=0$ and exit, by
taking $h^2>2B$. The even family has an open interval with $N=1$ and
exit. To see this take $h\uparrow d_*$. While $\chi>0$, $p$ is negative
after the start and decreasing, so the first zero occurs. The time to
reach $d_*/2$ tends to infinity by continuous dependence at the stationary
shape. On the passage from $d_*/2$ to zero, $b$ is bounded below by a
positive constant and $|p|\ge\sqrt{2(F(h)-F(d_*/2))}$. Since the gain
in $E$ equals $\int(b/2)|p|\,|\mathrm d \chi|$ along a monotone passage, the gain
is bounded below independently of $h$ near $d_*$. Hence $E>B$ by the
first zero and exit follows with no further zero.

Third, at an exit parameter $N$ is locally constant by transversality.
At a nonexit parameter with count $j$, all sufficiently close parameters
have count $j$ or $j+1$. Indeed choose a late time after the last zero
where $|\chi|>3d_*/4$ and $E$ is as close to $B$ as desired. Nearby
trajectories reach this time with the same count and the same strict
bounds, using the simplicity of the initial zero in the odd family.
If another zero is attained, on the way to it there is a passage from
$|\chi|=d_*/2$ to zero. The same lower bound on the energy gain applies,
since $b$ is uniformly positive and $E$ is already close to $B$.
Choose the initial deficit smaller than that gain. The extra zero is
then followed by exit, proving the local assertion.

\subsect{The sign on the two sides of the stable graph}

Fix the target $j$. A nearby parameter with an extra zero exits, as
just proved. We verify more precisely that the scalar residual has
opposite signs for exits of count $j$ and $j+1$ near the target hits.

Reflect the terminal scalar coordinate if needed, setting
$y=(-1)^j \chi$, $p_y=(-1)^j p$, so the target is $y=d_*$. At a common
late $s_*$, near the compact set of hits, $y$ is close to $d_*$ and
strictly below it. In the original normalization of size and energy,
the restriction of \eqref{eq:graph} is a graph
$p_y=P_*(\rho,y,H)$, because $\dd\tau/\dd s=(\rho/X)^{3/2}$ is
positive and smooth and the sphere coordinate $(3-y^2)/(3+y^2)$
has strictly negative derivative here. The sign of $\mathcal F_u$
is therefore the negative of the sign of $p_y-P_*$.

The graph has $P_*(\rho,d_*,H)=0$ by homothetic collapse and
$\partial_yP_*<0$ near the rest point by the negative shape eigenvalue
in \eqref{eq:mcg}. In particular $P_*>0$ just below $d_*$. While in
the chart, the sign of the difference from the graph is preserved by
uniqueness and local invariance. Above the graph, $y$ increases and
exits at $d_*$. Below the graph it cannot reach $d_*$ with positive
speed and must turn back or already be moving back.

For detail, choose a small velocity cutoff $\delta>0$ within the
chart and then a strip $d_*-\eta<y<d_*$ so narrow that $P_*<\delta/2$
and $F(y)+\delta^2/2>B$. Take $s_*$ sufficiently late and the
neighborhood of hits sufficiently small. While in this strip with
$|p_y|\le\delta$ the solution stays in the collision chart. In fact $X$
decreases, $\rho/X$ stays bounded, and $b'=A(y)-b^2/2$ keeps $b$
close to its positive limiting value by scalar comparison. These
conditions give closeness in the original variables by the smooth
change of coordinates at the end. Departure through $p_y=\delta$
forces exit at $d_*$ by the energy bound, and through $p_y=-\delta$
forces motion back toward zero. Indefinite residence would put the
point on the stable graph. Below the graph, upon moving back with
$p_y<0$ and $0<y<d_*$, one has $p_y'<0$, so zero is reached.
The energy gain proved above then forces exit. This proves the sign
assertion, including its consistency across all components of the
set of hits.

\subsect{Parity of the number of sign changes}

Off the compact set of nonexits of count $j$, label a parameter
by whether $N\le j$ or $N>j$. This label is locally constant there
by the local alternatives above, including at nonexits of other
counts. Near $h=0$ the label is $N>j$, and near the other end of
each parameter interval it is $N\le j$. In the odd family the omitted
higher speeds of negative physical energy have $h^2>2B$ and exit
with count zero, so there are no omitted hits.

Cover the target set by finitely many disjoint intervals as in the
transverse argument, with endpoints close enough to the set that the
sign assertion applies. This is possible by compactness, taking
finite unions of small intervals and merging any touching ones.
On the complement the label does not change within any component.
Thus an odd number of the intervals have different labels at their
two ends. On each, the mod-two degree of the scalar residual is one
exactly when the endpoint signs differ, by the interval formula for
degree. The total degree is one.

\begin{proof}[Completion of Theorem \ref{th:count}]
Lemma \ref{lem:trans} and the calculation above give degree one on
the equal-mass slice of \eqref{eq:residual}. By Lemma \ref{lem:compact}
and the continuation argument following it, the prescribed masses
also have degree one. A hit therefore exists. Reflection gives exactly
$2j$ or $2j+1$ crossings according to the shooting surface. The
interior has no collisions, since the graph gives a regular limiting
shape and the finite part of the shot is regular. The equilateral
homothetic solution supplies zero. Scaling gives each negative energy.
\end{proof}

\sect{The sharp exponential rate}\label{sec:rate}

We identify a single rate which governs the largest possible endpoint
scale of a long run. The Euler shape $E$ is the equatorial critical
point on the letter 1 arc. It is unique and nondegenerate along the arc.
Indeed each summand of $V$ there is a positive multiple of the cosecant
of a half-angle measured from its binary point, taking the angle in
$(0,2\pi)$. Each is strictly convex with positive second derivative,
and $V$ diverges at both endpoints. Write $V_E=V(E)$ and put
\begin{equation}\label{eq:rate}
 A_E=\sqrt{2V_E},\qquad
 \omega=\sqrt{4E\cdot\nabla V(E)-V_E/8},\qquad
 \gamma=\frac{\pi A_E}{2\omega}.
\end{equation}
The expression under the square root for $\omega$ is positive by
Section \ref{sec:compact}. If the masses have not been normalized,
one may divide each by $m_1$ when computing the ratio $A_E/\omega$,
since scaling all masses together scales $V$ and its derivatives by
the same constant. For equal masses the eigenvalue ratio
$\nu/V_E$ there is $24/10$, giving $\gamma=\pi\sqrt{20/51}$.

\begin{theorem}[Sharp exponential law]\label{th:rate}
Fix the masses and $H<0$, with $J=0$. For $n\ge3$ let $R_n$ be the
supremum of $\min(\rho(t_1),\rho(t_n))$ over all blocks $1^n$ on
complete collision-free solutions, with body 1 of minimum mass.
Then for positive constants depending only on the masses,
\begin{equation}\label{eq:sharp}
 C_1 e^{-\gamma n}\ \le\ |H| R_n\ \le\ C_2 e^{-\gamma n}.
\end{equation}
The upper bound applies also to individual regular segments without
any continuation hypothesis.
\end{theorem}

\subsect{Time spent near rest points}

Take $H=-1$ and restrict a run to the interval from the second through
the penultimate syzygy. On this interval $V$ and its derivatives are
bounded by Lemma \ref{lem:peri}, so $\rho\le V$ and $a,w$ are bounded.
By Lemma \ref{lem:time} its physical duration is bounded. Just as in
Lemma \ref{lem:compact}, integration of \eqref{eq:lj} with bounded
endpoint $\dot I=2\sqrt\rho\,a$ and then of \eqref{eq:mcg} gives
\begin{equation}\label{eq:integral}
 \int(\rho+|w|^2)\dd s\le C .
\end{equation}
The same bounds hold on the entire positive half of the symmetric
hits constructed in Theorem \ref{th:count}, uniformly in $j$. Indeed
the estimates through \eqref{eq:remain} and the subsequent integral
bounds in Lemma \ref{lem:compact} did not use $j$. Scaling to $H=-1$
changes size by a factor bounded above and below.

In the resulting compact set of states the only rest points at
$\rho=0$ in the closed sector are the two signs of $a$ at $E$ and
at each $L^\pm$. The time spent outside any fixed neighborhoods of
these points is uniformly bounded in $s$. To prove this, each unit
interval starting outside those neighborhoods must consume a fixed
positive amount of \eqref{eq:integral}. Otherwise passage to a limit
would give $\rho=w=0$ on the unit interval and hence a rest point at
its beginning. Integrate this lower bound over the indicated starting
times and interchange the integrals, allowing one unit at a finite end.
All speeds in $s$ are bounded on the compact set.

At the incoming Euler point $P=(0,E,-A_E,0)$, in the order
$(\rho,S,a,w)$, the energy-restricted vector field is hyperbolic.
The radial eigenvalue is $-A_E$. The longitudinal Hessian is positive,
giving real shape eigenvalues of opposite sign as in Section
\ref{sec:compact}. Reflection across the equator decouples the
height direction, whose eigenvalues by \eqref{eq:height} are
$A_E/4\pm i\omega$. We will use the following elementary consequence.
On any interval lying in a sufficiently small fixed ball about $P$,
\begin{equation}\label{eq:local}
 \int \operatorname{dist}((\rho,S,a,w),P)\dd s\le C .
\end{equation}
Indeed in a smooth chart write $x'=B x+g(x)$ with $|g|\le\epsilon|x|$.
Integrate the stable projection from the left end and the unstable
projection from the right. Their linear kernels are bounded by
$C e^{-c|s-t|}$. Integration over the interval bounds $\int |x|$ by a
constant times the endpoint norms plus $C'\epsilon\int|x|$. A small
enough ball allows absorption.

On such an interval of length $D$ the number of crossings satisfies
\begin{equation}\label{eq:phase}
 N=\omega D/\pi+O(1),\qquad
 \log\frac{W_{\rm start}}{W_{\rm end}}=A_E D+O(1).
\end{equation}
In fact $\zeta=\rho^{1/4}z$ satisfies $\zeta''+Q\zeta=0$ with
$Q=\omega^2+O(\operatorname{dist}(\cdot,P))$ by \eqref{eq:height}.
The continuous phase defined by $(\zeta,\zeta'/\omega)=R(\sin\theta,\cos\theta)$
has $\theta'=\omega+(Q-\omega^2)\sin^2\theta/\omega$.
It is increasing in the ball. Integrate and use \eqref{eq:local}.
The second formula follows in the same way from
$(\log W)'=a+u'/(4u)$, since $u(E)>0$.

\subsect{The upper bound}

Orient each monotone branch of $W$ on the restricted interval toward
decreasing $W$, reversing velocities if necessary. The outgoing Euler
point has a neighborhood excluded by $(\log W)'\le0$. Take disjoint
small outer balls about all rest points, with the ball about $P$
as in \eqref{eq:local}, and concentric smaller inner balls. Only
boundedly many components of visits to the outer ball about $P$
can meet its inner ball. Except at an endpoint, each such visit
requires travel through the intervening annulus at bounded speed,
and total time outside the inner balls is bounded.

Only boundedly many crossings occur outside these selected visits.
Indeed the coefficient $Q$ is bounded on the compact state set,
so distinct zeros are uniformly separated in $s$ by Sturm comparison.
At any such crossing the state lies outside the inner Euler balls
and is a fixed distance from all the Lagrange balls, since $z=0$.
A short interval around each such crossing therefore avoids all
balls of half the inner radii, by the speed bound. Take these
intervals disjoint and use the time bound outside the smaller balls.

Sum \eqref{eq:phase} over the selected visits. The other parts can
only decrease $W$. Thus on a branch with $N$ letters,
\[
 \log(W_{\rm start}/W_{\rm end})\ge (\pi A_E/\omega)N-O(1).
\]
One branch contains at least $(n-2)/2$ letters. Its starting $W$
is bounded. On the full interval the minimum of $W$ occurs at an
end by concavity, so one of the original extreme letters has
$W\le C\exp(-\gamma n)$. At a syzygy $\rho\le C W$ in this sector.
The degenerate restricted interval for $n=3$ uses just the bound
on $W$ at the second letter. This proves the upper estimate.

\subsect{Matching runs}

Consider the symmetric hits after normalization to $H=-1$.
Stop the positive half at its $j$th positive crossing for $j\ge1$.
We show that before this stop the time in $s$ outside the selected
Euler visits is bounded independently of $j$. It suffices to exclude
arbitrarily late approaches to Lagrange rest points before the stop.

Suppose such approaches occur at $s_k\to\infty$ along a sequence of
hits. Since $\rho$ is bounded above, the denominator in
\eqref{eq:remain} is at least $c s_k$ at the corresponding physical
times. Thus the remaining physical times tend to zero. The tail
estimates in Lemma \ref{lem:compact} give $\int_{s_k}^\infty \rho\dd s\to0$
and $a(s_k)\le a_L+o(1)$ by \eqref{eq:mcg}. Only an incoming
Lagrange point is possible. But then $a(s_k)\to a_L$ and also
$\int_{s_k}^\infty|w|^2\dd s\to0$. As in that lemma the whole tail
stays close to an equilateral shape, contradicting the remaining
crossing. This proves the asserted exclusion for some fixed small
balls and all sufficiently large $s$.

Consequently, up to the stop, the selected visits account for all
but bounded time. Write $s_j$ for the stopping time. The first
formula in \eqref{eq:phase} gives $j=\omega s_j/\pi+O(1)$.
By \eqref{eq:local}, integration of $(\log\rho)'=a$ gives
$\log\rho(s_j)=-A_E s_j+O(1)$, using bounded initial log size.
The two extreme sizes are equal by reflection and $n=2j$ or $2j+1$.
They are therefore bounded above and below by fixed positive
multiples of $e^{-\gamma n}$. Lemma \ref{lem:generic} below allows
arbitrarily close approximation of these finite segments by complete
orbits, including rescaling to the same energy. This proves
Theorem \ref{th:rate} and the quantitative assertions of Theorem
\ref{th:main}.

\subsect{The local pattern inside every long run}

The preceding proof also gives a limiting ratio which does not require
maximizing an endpoint size. It is a statement about consecutive
alignments of the actual orbit.

\begin{corollary}\label{cor:pattern}
Split a run at the maximum of $W$, allowing an empty branch.
On either branch order crossings in the direction of decreasing $W$
and write $\rho_k$ for their sizes and $\Delta_k$ for the positive
physical time between crossings $k$ and $k+1$. For crossings with
the numbers of letters on \emph{both} sides on that branch tending
to infinity, the shapes tend to $E$ and
\[
 \frac{\rho_{k+1}}{\rho_k}\longrightarrow e^{-2\gamma},
 \qquad
 \frac{\Delta_{k+1}}{\Delta_k}\longrightarrow e^{-3\gamma}.
\]
This holds along any sequence of such blocks for fixed masses.
\end{corollary}
\begin{proof}
Normalize to $H=-1$ and discard the two extreme letters of the full
run. Use the chosen direction of time. The upper-bound proof shows
that outside any fixed small ball about $P$ only boundedly many letters
occur on a decreasing branch. Thus there are earlier and later letters
on the branch whose states approach $P$, by taking the closest state
to $P$ on each side. We may choose the earlier one from the first
half of the preceding letters and the later one from the last half
of the following letters. By the uniform separation of zeros in $s$,
their $s$ distances from the observed crossing tend to infinity.

At the earlier letter $\rho\to0$. On the interval up to the later one
the remaining physical duration tends to zero. Indeed the earlier
letter has a following unit of $s$ on which $\rho$ stays small by
boundedness of $a$. The physical time of this unit tends to zero,
and $\int \rho^{-3}\dd t=\int \rho^{-3/2}\dd s$ over the unit diverges.
Estimate \eqref{eq:remain} applies from the earlier letter to the later
one, since its proof only needs initial $\dot W\le0$ and positivity
throughout. By Cauchy--Schwarz and the bound for $\int\dd t/\rho$,
the integral of $\rho$ in $s$ over this interval tends to zero.
The endpoint values of $a$ both tend to $-A_E$, so \eqref{eq:mcg}
gives $\int |w|^2\dd s\to0$ as well.

Center time at the observed letter. Every limit on compact $s$ intervals
therefore has $\rho=w=0$ throughout and is an equatorial rest point
in the closed sector. Its $a$ is $-A_E$, so it is $P$. This gives
convergence to $P$ on compact intervals. Although height itself tends
to zero, the phase equation used to prove \eqref{eq:phase} has speed
converging uniformly to $\omega$. Thus the next two crossings have
$s$ offsets tending to $\pi/\omega$ and $2\pi/\omega$.
The ratio $\rho(s)/\rho(0)$ tends uniformly to $\exp(-A_Es)$ on these
intervals by integration. The first limit follows, and integrating
$\dd t=\rho^{3/2}\dd s$ over the two gaps gives the second.
\end{proof}

\sect{From an orbit segment to a complete itinerary}\label{sec:ext}

We give the measure argument because full phase-space null sets alone
give no conclusion on the hypersurface $J=0$.

\begin{lemma}\label{lem:generic}
For arbitrary positive masses, every nonempty open set of planar initial conditions
relative to $J=0$, $H<0$ contains complete collision-free orbits. Every
noncollinear such orbit has infinitely many syzygies in each direction.
Consequently a finite block with regular transverse crossings on a
negative-energy segment occurs on a complete orbit, at any chosen negative
energy after rescaling.
\end{lemma}
\begin{proof}
Use orthonormal mass Jacobi coordinates $Q=(X,Y)\in\R^4$ and velocities
$V$, so $T=|V|^2/2$, $I=|Q|^2$ and $J=(\mathcal J Q)\cdot V$, with
$\mathcal J$ the simultaneous quarter turn. By Liouville's theorem the
flow preserves the smooth measure on the regular level $J=0$ given by
\[
 \frac{\mathrm d^4Q}{|Q|}\,\mathrm d^3 V\big|_{(\mathcal J Q)^\perp}.
\]
Indeed this is the disintegration of volume in the conserved coordinate
$J$, with invariance on the specified level by smoothness in local charts.
Work on a bounded time horizon with $-C\le H\le-c<0$, and let $l$ be
the smallest mutual distance. Then $l\le C_1$ and $|V|\le C_2/\sqrt l$.

For completeness, every finite future singularity here is a triple or a
separated binary collision. Since $I''=4H+2U$ is bounded below, $I$ has
a limit, possibly infinite. If it tends to infinity, the pair at distance
$\le C_1$ is eventually unique and fixed. The vector to the distant third
body from that pair's center of mass has bounded acceleration and cannot
diverge in finite time. If $I$ tends to a positive finite value, then
$l\to0$. Otherwise, along a sequence approaching the singular time,
all distances exceed some fixed $\epsilon>0$. Bounded inertia bounds
the positions in the center-of-mass frame. The bound on $U$ and energy
conservation bound all velocities on this sequence. The states thus lie
in a compact subset of the collision-free phase space. Local existence
gives a common positive continuation time there, extending the solution
past the singular time. Again the close pair is eventually fixed, and the exterior
Jacobi velocity is bounded. The remaining case $I\to0$ is total collapse.

For a nonnegative phase function the integral of its time integral
over initial data, stopping at the singularity or horizon, is bounded
by the horizon times its phase integral on the energy window. This
follows by change of variables on the open domain of each time map
and Tonelli's theorem. Use first
\[
 \eta^{-1}\mathbf1_{\{\eta<|Q|<2\eta\}}\,|V|
\]
for small $\eta>0$. Its time integral is at least one on a passage across
the shell. The three-dimensional velocity shell at each $Q$ has volume
$O(l^{-1/2})$, since the squared speed ranges over a bounded interval.
The phase integral is bounded by
\[
 C\eta^{-2}\int_{|Q|<2\eta} l^{-1}\dd^4 Q=O(\eta).
\]
Here each pair distance is the norm of a surjective linear map into
$\R^2$, so the rescaled integral is finite.

For a separated binary use the Jacobi vector $X$ of the pair,
and impose $1/M\le |Y|\le M$, $|\dot Y|\le M$ on the shell
$\eta<|X|<2\eta$. Use the same integrand with this shell.
Eliminate the component of $\dot Y$ perpendicular to $Y$ by $J=0$,
at cost $1/|Y|$. For each bounded radial exterior speed the remaining
velocity region in $\dot X$ has area $O_M(1)$, since the quadratic form
$|\dot X|^2+(X\times\dot X)^2/|Y|^2$ lies in an interval of bounded
length and its eigenvalues are at least one. Thus the phase integral
is $O_M(\eta^{-1}\eta^2\eta^{-1/2})=O_M(\sqrt\eta)$.
Pass to $\eta\downarrow0$ along a sequence and use Fatou's lemma,
then exhaust in $M$, horizons and energy windows. Both singular sets
are null, also backwards. Every nonempty relative open set has positive
measure.

Lemma \ref{lem:time} now gives infinitely many syzygies in each
direction on every complete noncollinear orbit. Analyticity excludes
a finite accumulation.
Finally, transversality and compact-interval continuous dependence
preserve a prescribed finite block, including the absence of extra
zeros between its letters. Use the relative open set just obtained,
then the scaling $q(t)\mapsto\lambda q(t/\lambda^{3/2})$, which divides
energy by $\lambda$ and preserves $J=0$.
\end{proof}

\begin{proof}[Completion of Theorem \ref{th:main}]
Take the solution from Theorem \ref{th:count} for a positive count.
Choose a compact regular segment containing all its crossings in its
interior. Lemma \ref{lem:generic} realizes the block on a complete
collision-free orbit. The bounds in Sections \ref{sec:duration} and \ref{sec:rate} give
the duration and size estimates. In particular, an infinite run
on a complete orbit would have a finite accumulation of zeros.

In fact a regular infinite run cannot even accumulate at a finite
singular endpoint. Suppose there is such a run, directed forward,
and set $H=-1$. Starting at the second letter, all compact-state
bounds and \eqref{eq:integral} hold to the end by applying them to
successively longer blocks. Uniform separation of zeros in $s$
implies infinite forward $s$ length. As in Lemma \ref{lem:compact},
$\rho,w\to0$, $a$ has a negative limit and the state approaches a
rest point. Infinitely many equatorial crossings force that point
to be $P$. But on the resulting tail the integrable bound
\eqref{eq:local} gives $\int |Q-\omega^2|\dd s<\infty$ for the
transformed height equation. For a nonzero solution its amplitude
$R=(\zeta^2+(\zeta'/\omega)^2)^{1/2}$ satisfies
$|(\log R)'|\le |Q-\omega^2|/\omega$, so is bounded below there.
This contradicts $\zeta=\rho^{1/4}z\to0$ and
$\zeta'=\rho^{1/4}(z'+az/4)\to0$.
\end{proof}

\sect{The shortest lifetime and an isolation gap}\label{sec:life}

Immediately after asking about counts, Montgomery \cite{M07}
asks whether the equilateral solution minimizes the length of the
maximal time interval. In this section only, include collinear motions
and use the usual continuation through binary collisions. The elementary
minimum is related to Gordon's fixed-time action principle for Kepler
orbits \cite{Gordon}. We claim no priority for the lower bound.
The point here is the positive gap above the minimum.
We prove a stronger isolation statement.

\begin{theorem}\label{th:life}
For fixed positive masses, $J=0$ and $H=-h<0$, the shortest maximal
lifetime is
\[
 T_L=\frac{\pi V_L}{\sqrt2\,h^{3/2}},\qquad
 V_L=\frac{(\sum_{i<j}m_i m_j)^{3/2}}{\sqrt M}.
\]
Only the equilateral homothetic motion attains it. There exists
$\delta>0$, depending only on the masses, such that every other
maximal solution has lifetime at least $(1+\delta)T_L$.
\end{theorem}

\subsect{Endpoints and integral identities}

For clarity we justify the endpoint facts used here.
In mass Jacobi coordinates based on an isolated close pair, regard the
inner vector as a complex number $X$. The Levi-Civita change
$X=\xi^2$, $\Pi=2\bar\xi\dot X$ preserves the canonical one-form
off zero. On the prescribed energy level multiply the Hamiltonian
minus its level by $|\xi|^2$, so $\dd t=|\xi|^2\dd\lambda$.
The new Hamiltonian near an isolated binary has form
\[
 |\Pi|^2/8-c+|\xi|^2\big(|P_Y|^2/2+h-U_{\rm ext}(\xi^2,Y)\big),
 \qquad c>0,
\]
with $U_{\rm ext}$ smooth there, $Y$ the exterior vector and $P_Y$
its momentum. At $\xi=0$ the velocity $\mathrm d\xi/\mathrm d\lambda$
is nonzero on this level. The continuation is unique up to the sign
of the lift and gives $|X|\asymp|t-t_b|^{2/3}$ locally. In particular
$U$ is locally integrable, $\dot I$ is continuous and \eqref{eq:lj}
holds in the integral sense across the event. So do the integrated
$a$ equation and energy identities used below, since $\rho>0$ there
and kinetic energy is locally integrable. The shape is locally absolutely
continuous in physical time. For a collinear solution choose any
containing plane.

The only finite maximal endpoints are total collisions. Indeed the
argument in Lemma \ref{lem:generic} using $\ddot I\ge-4h$ still applies.
If $I$ has a finite positive limit and no continuation exists, the same
pair must stay close with distance tending to zero and bounded exterior
velocity. In the lifted variables $\Pi$ is bounded by the new energy
identity. At a finite limiting $\lambda$ regular continuation follows.
An infinite limiting $\lambda$ with $\xi\to0$ is impossible, since
$\mathrm d\xi/\mathrm d\lambda=\Pi/4$ has norm bounded below and
bounded derivative there. This also excludes accumulation of binaries
at positive finite size. If $I\to\infty$, the bounded exterior
acceleration again gives a contradiction.

Consider then an orbit of finite lifetime $T$, with $I\to0$ at both
ends. Near the future end $\ddot I>0$ since $U\ge V_L/\rho$.
Thus $\dot I$ increases to a nonpositive finite limit. Integrating
\eqref{eq:lj} implies $\int U\dd t<\infty$ there. In particular
$\int \rho\dd s=\int\dd t/\sqrt\rho<\infty$. Now $a$ is negative
there and $a'\ge-h\rho$, so $a$ has a finite limit and $\dot I=2\sqrt\rho\,a$
tends to zero. The past argument is identical after reversal.
The time $s$ has infinite extent both ways by $\rho'=a\rho$.
Integration of \eqref{eq:mcg} gives $\int|w|^2\dd s<\infty$.
Taking sequences with $w\to0$ at the two ends and using energy gives
\[
 a(-\infty)\ge A_L,\qquad a(+\infty)\le -A_L,\qquad A_L=\sqrt{2V_L}.
\]
Here $V_L$ follows by evaluating $V$ at equal distances using
$M I=\sum m_i m_j d_{ij}^2$.

\subsect{The minimum}

Integrating \eqref{eq:lj} and using energy gives
$\int U\dd t=2hT$ and $\int T_{\rm kin}\dd t=hT$.
Use a second time $\dd\tau=\dd t/\rho$ of total length $B$ and
put $x=\sqrt\rho$. Then $x$ vanishes at both ends and
\[
 B\le 2hT/V_L,\qquad \int_0^B x^2\dd\tau=T,\qquad
 \int_0^B x_\tau^2\dd\tau=\tfrac14\int\dot\rho^2\dd t\le hT/2 .
\]
Thus $x\in H^1_0(0,B)$, and the Dirichlet inequality gives
$B\ge\pi\sqrt{2/h}$. Combining the bounds proves $T\ge T_L$.
The radial equilateral solution obeys
$\dot\rho^2/2=V_L/\rho-h$, giving the stated time by integration.
Equality requires $V=V_L$ throughout, hence fixed equilateral shape
and no rotation by $J=0$.

\subsect{Why other motions cannot approach the minimum}

By scaling set $h=1$. Suppose a sequence of other solutions has
$T\to T_L$. Then $B\to\pi\sqrt2$ and the radial Dirichlet inequality
approaches equality. On rescaling the domains to $[0,1]$, the
functions $x$ converge uniformly to the positive first sine mode with
the limiting normalization. Indeed the $H^1$ bound gives uniform
subsequential convergence, lower semicontinuity gives equality for
the limit, and the norm and nonnegativity fix the multiple.
In the original $\tau$ coordinates the comparison mode is
$\sqrt{V_L}\sin(\pi\tau/B)$. Consequently
\[
 \int \rho\dd s=\int_0^B x\dd\tau\longrightarrow 2A_L,
 \qquad
 \int_0^B(V-V_L)\dd\tau=2T-BV_L\longrightarrow0 .
\]
The integrated $a$ equation and its endpoint inequalities give
\[
 0\le \tfrac18\int |w|^2\dd s
 =a(+\infty)-a(-\infty)+\int\rho\dd s\longrightarrow0,
 \qquad |a|\le A_L+o(1)
\]
uniformly. In fact $a(-\infty)-a(+\infty)$ lies between $2A_L$
and $\int\rho\dd s$, so both endpoint bounds approach equality.
Integrating from either end gives the uniform estimate.

For fixed $\epsilon>0$ let $D$ be the times when $V\ge V_L+\epsilon$,
including binary points. Its $\tau$ measure tends to zero, so
$\int_D \rho\dd s=\int_D x\dd\tau\to0$. On $D$, energy gives
$\epsilon\le |w|^2/8+\rho+o(1)$ almost everywhere. Hence its $s$
measure tends to zero, and Cauchy--Schwarz gives
$\int_D |w|\dd s\to0$. The entire shape curve must lie arbitrarily
close to one equilateral point. Indeed it meets the complement of $D$,
and passage from $V\le V_L+\epsilon$ to $V\ge V_L+2\epsilon$ costs
a fixed positive spherical length inside $D$ by separation of the two
closed sets. Take $\epsilon$ small and use the two isolated minima.

Finally, near either minimum $L$, set $f=1-S\cdot L$. Then
\[
 \frac{\mathrm d}{\mathrm dt}(\rho^2\dot f)
 =\rho^2|\dot S|^2(S\cdot L)
   -\frac4\rho L\cdot\nabla_{\mathbb S^2} V\ge0 ,
\]
strict if $S\ne L$. This follows from the positive definite Hessian
at $L$, since the tangential projection of $L$ points toward $L$
along the short geodesic. For the curves now confined near $L$,
energy bounds $w$, so $\rho^2\dot f=-\sqrt\rho\,w\cdot L$ tends to
zero at both ends. Monotonicity forces the equilateral motion
throughout, a contradiction. This proves the gap and Theorem \ref{th:life}.

\sect{The area of a brake cylinder}\label{sec:brake}

Moeckel, Montgomery and Venturelli \cite{MMV} study the passage from
rest to the first syzygy. For equal masses, Umehara and Tanikawa
\cite{UT} address free fall near the equilateral homothetic collision.
We could not check their full text for overlap with the area estimate.

Drop the three bodies from rest. Modulo scale and rotation, initial
triangles of positive orientation form the upper hemisphere. Let
$\mathcal B_n$ consist of the points whose first $n$ syzygies are all
of type 1, with no collision through these crossings. This is the
constant-word cylinder in the terminology of \cite{HHMT}. We find
the exponential rate of its full spherical area. This involves a
second eigenvalue in addition to the spiral rate.

Use equatorial longitude $x$ measured from $E$ and height $z$, so
area is $\dd x\dd z$. On the arc containing $E$ put
\[
 d=\partial_{xx}V(E)>0,\qquad
 \alpha=A_E/4,\qquad \beta=\alpha+\sqrt{\alpha^2+4d},
 \qquad D_n=n\pi/\omega .
\]
Thus $\alpha$ is the real part of the height eigenvalues and
$\beta>\alpha$ is the expanding longitudinal eigenvalue at $P$.

\begin{theorem}\label{th:brake}
For any positive masses with $m_1$ minimal, the sets $\mathcal B_n$
shrink to $E$ in the sense that they eventually lie in every
neighborhood of $E$. There are constants $0<c<C$ such that, for
all sufficiently large $n$,
\begin{align*}
 &z\le C e^{-\alpha D_n}\quad\text{throughout }\mathcal B_n,\\
 &\operatorname{diam}\{x:(x,z)\in\mathcal B_n\}\le C e^{-\beta D_n}
     \quad\text{for every nonempty slice},\\
 &\operatorname{length}\{x:(x,z)\in\mathcal B_n\}\ge c e^{-\beta D_n}
     \quad\text{if }0<z<c e^{-\alpha D_n}.
\end{align*}
In particular, with comparison constants independent of $n$,
\[
 \operatorname{area}(\mathcal B_n)\asymp
           \exp\left(-\frac{\pi(\alpha+\beta)}{\omega}n\right).
\]
The same order holds for probability under any initial density
continuous and strictly positive at $E$ with respect to spherical area.
\end{theorem}

For equal masses, $\alpha/\omega=\sqrt{5/51}$ and
$\beta/\omega=(\sqrt5+\sqrt{237})/\sqrt{51}$. Indeed $V_E=5/\sqrt2$
and differentiation in \eqref{eq:aff} gives $d/V_E=29/20$.
The height exponent $\pi\sqrt{5/51}$ corresponds to the factor
discussed for the isosceles initial conditions in \cite[Section 9]{HHMT}.
The area exponent for equal masses is
$\pi(2\sqrt5+\sqrt{237})/\sqrt{51}$.
The second exponent controls the width at fixed height, without
assuming that horizontal sections are intervals.

\subsect{Uniform residence near the Euler point}

Use $H=-1$ by starting at $\rho=V(S)$, $a=w=0$. Reflect through
the initial time to obtain a full run of length $2n$. From the
initial instant to the $(n-1)$st forward crossing, we have the
uniform compact bounds and integral estimate \eqref{eq:integral}
of Section \ref{sec:rate}. In particular $W$ decreases since its
initial derivative is zero. Fix a small ball about $P$ throughout
which $a<a_L-\epsilon$ for some $\epsilon>0$. This is possible
because $V_E>V_L$. For large $n$ let $s^+$ be the last crossing
inside this ball up to and including the $(n-1)$st. Its index is
$n-O(1)$ by the upper-bound proof of Theorem \ref{th:rate}.
In particular $s^+\to\infty$ uniformly by separation of zeros.

The total time in $s$ up to $s^+$ outside any fixed small
neighborhood of $P$ is bounded. To verify this, an approach to
either sign of a Lagrange rest point at times $s_i\to\infty$ before
$s^+$ is impossible. Indeed \eqref{eq:remain} with the endpoint at
$s^+$ shows that the remaining physical length tends to zero, since
$\rho$ is bounded above. As before, the bound on $\int\dd t/\rho$
then gives $\int_{s_i}^{s^+}\rho\dd s\to0$. Thus
$a(s^+)\ge a(s_i)-o(1)\ge a_L-o(1)$, a contradiction.
This excludes fixed small Lagrange neighborhoods at all sufficiently
late times, by contradiction with shrinking neighborhoods. The
outgoing Euler point is excluded by monotonicity of $W$. The time
bound outside neighborhoods of all rest points in Section
\ref{sec:rate} now gives the assertion. Using the bounded number
of selected visits and \eqref{eq:phase} we obtain
\[
 s^+=D_n+O(1).
\]

In fact for every sufficiently small ball $U$ about $P$ there
exists $K$ such that all these trajectories stay in $U$ on
$[K,D_n-K]$ for large $n$. Otherwise center time at an offending
state whose distances in $s$ from both ends of $[0,s^+]$ diverge.
The bounded time outside every neighborhood of $P$ gives an earlier
and a later state approaching $P$, both with times tending to
infinity and at diverging time distances from the center. As above,
the integral of $\rho$ between them tends to zero. The two endpoint
values of $a$ force the integral of $|w|^2$ to tend to zero too.
A compact-interval limit about the offending state is therefore a
rest point with $a=-A_E$, necessarily $P$. This proves the claim.

We also have convergence of the initial shapes to $E$. For any
subsequential limit of the initial data, the last residence assertion
forces its forward orbit to tend to $P$. Such an orbit must be
collinear. Indeed $\zeta=\rho^{1/4}z$ and $\zeta'$ tend to zero,
whereas for a nonzero solution the oscillator norm
\[
 R=\sqrt{\zeta^2+(\zeta'/\omega)^2},\qquad
 |(\log R)'|\le |Q-\omega^2|/\omega
\]
cannot tend to zero by \eqref{eq:local}. On the equatorial arc a
release from rest away from $E$ moves strictly away from it by
$\frac{\mathrm d}{\mathrm dt}(\rho^2\dot x)=4V_x/\rho$ and strict convexity.
Thus the limiting release is at $E$.

\subsect{Two expansion rates and a lower bound on width}

Work near $P$ on $H=-1$ with $a$ eliminated by the negative square
root. Use coordinates $\rho,x,x',z,z'$ about $P$, making a constant
linear change of the longitudinal pair to eigen-coordinates $F,G$
for rates $\beta$ and $\beta_-=\alpha-\sqrt{\alpha^2+4d}<0$.
Specifically $F=(x'-\beta_-x)/(\beta-\beta_-)$ and $G=x-F$.
Put the height pair in real rotation-dilation coordinates. Denote
the combined state by $y=(F,Y)$ with $Y$ collecting everything else.
In the resulting Euclidean norm the linear part $B$ on $Y$ has
symmetric part at most $\alpha$ times the identity.

For a fixed large time $s_0$ the map from initial $(x_0,z_0)$ to
$y(s_0)$ is smooth near the Euler release. Its $x_0$ derivative
there has nonzero $F$ component and can be made as close in direction
to the $F$ axis as desired by taking $s_0$ large. In fact the variation
is purely longitudinal by equatorial reflection and $V_x(E)=0$.
Its longitude $b$ satisfies
\[
 b''+(a/2)b'=4db,\qquad b(0)=1,\quad b'(0)=0
\]
along Euler homothety. It is positive and increasing. The logarithmic
derivative obeys $p'=4d-ap/2-p^2$ with $p\ge0$ and $a\to-A_E$.
Comparison with the two constant bounding coefficients gives
$p\to\beta$. Hence, after shrinking the initial neighborhood,
differences at fixed $z_0$ satisfy $|\Delta Y|\le|\Delta F|/2$
and $|\Delta F|\asymp|\Delta x_0|$ at $s_0$, by integration of the
derivatives with $\partial_{x_0}F$ of fixed sign.

As long as two such trajectories stay in a sufficiently small ball
about $P$, their difference satisfies the linearized equation at
$P$ plus a term of norm at most
$C(|y_1|+|y_2|)|\Delta y|$. The cone $|\Delta Y|\le|\Delta F|$
is forward invariant there. On its boundary the upper derivative
of $|\Delta Y|-|\Delta F|$ is at most
$(\alpha-\beta+C\sup |y_i|)|\Delta F|<0$ for distinct states.
In the cone the logarithmic derivative of $|\Delta F|$ differs from
$\beta$ by at most $C(|y_1|+|y_2|)$. Thus \eqref{eq:local} yields
\begin{equation}\label{eq:exp}
 |\Delta F(s)|\asymp e^{\beta(s-s_0)}|\Delta x_0| .
\end{equation}
Also the oscillator norm satisfies
\begin{equation}\label{eq:osc}
 R(s)\asymp z_0,\qquad \rho(s)\asymp e^{-A_E(s-s_0)},\qquad
 |z(s)|+|z'(s)|\asymp z_0 e^{\alpha(s-s_0)}
\end{equation}
for $z_0>0$. Indeed on $[0,s_0]$ the coefficient is uniformly bounded
and $R(0)=\rho(0)^{1/4}z_0$. Thereafter integrate the logarithmic
bound on $R$ and $\rho'=a\rho$, using \eqref{eq:local} for both errors.
Constants may depend on the fixed $s_0$.

Choose $s_0\ge K$ as above. Applying \eqref{eq:exp} and \eqref{eq:osc}
at $D_n-K$ gives the diameter and height upper bounds. For the lower
bound choose a box inside the same ball with
$0\le\rho\le r_0$, $|F|,|G|\le r$ and height-pair norm at most $r$.
Choose $r_0$ small first and take $s_0$ large enough that the Euler
release has $\rho(s_0)<r_0/2$ and the derivative property holds.
We can now take $r$ arbitrarily small. Indeed for each fixed $\rho$
the transverse vector field vanishes on the radial Euler line, so
in the box the errors in the $F,G$ equations are $O((r_0+r)r)$.
At $F=\pm r$ the field therefore points strictly outwards and at
$G=\pm r$ strictly inwards. The radius decreases. Keep the box so
small that every equatorial crossing in it is of type 1.

Take $r$ sufficiently small for the local inverse in $F$ at $s_0$.
At each sufficiently small fixed $z_0$ an interval of initial
longitudes maps across $-r\le F\le r$, starting strictly inside
the other bounds. At $z_0=0$
the height pair is zero and $|G|\le r/2$ over the interval by the
derivative estimate relative to the Euler release. The strict bounds
persist for small $z_0$ by continuity. The trajectories up to $s_0$
remain regular near the Euler homothety and can cross only in letter 1.

Fix $s_f=D_n+C_0$ with $C_0$ large enough that residence in the
box from $s_0$ to $s_f$ forces at least $n$ crossings by
\eqref{eq:phase}. For $0<z_0<c e^{-\alpha D_n}$, with $c$ sufficiently
small, \eqref{eq:osc} prevents any height exit through this time.
Only exits at $F=\pm r$ remain possible. At fixed $z_0$ map the
initial interval to the value of $F$ at $s_f$ or at first exit,
whichever comes first. This map is continuous by strict outward
crossing and takes the two endpoint values $-r,r$. The points staying
through $s_f$ therefore map onto $(-r,r)$. On this set the upper
estimate in \eqref{eq:exp} bounds the Lipschitz constant by
$C e^{\beta D_n}$. Since a Lipschitz map increases one-dimensional
measure by at most its Lipschitz constant, the surviving longitudes
have length at least $c' e^{-\beta D_n}$. They belong to $\mathcal B_n$.
The cylinders are open by transversality, and integration in $z_0$
proves the area formula and Theorem \ref{th:brake}.

\sect{Further remarks}

For every mass triple the constant itinerary of a chosen lightest body lies in the closure but
outside the image of the syzygy coding. Even introducing additional
symbols cannot produce the exact image by a continuous coding from
a compact shift space, since its image would be compact. The loss
of compactness has a mechanical signature. When a run grows, at least
one of the two extreme alignments occurs at exponentially small size.
A close approach of just two bodies cannot account for the long run.

There is an important distinction between the two existence statements.
The orbits with a prescribed total number of crossings end in triple
collision. The complete orbits carry the same finite block, and must
change letter on both sides. The argument gives no control of their
other letters. In particular it leaves open the realization of
general reduced classes at zero angular momentum.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}